\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A fixed cubic with one integral witness},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries A fixed cubic with one integral witness}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Over suitable recursive localisations of the integers, a
fixed plane cubic has exactly one point for each input in a
prescribed computably enumerable set and no points otherwise.
An affine substitution encodes the program and its input.
The first coordinate is a positive integer and the second is
the reciprocal of a product of two or three distinct primes.
A sieve supplies the primes, and a height bound and a cubic
cover exclude other points even after further primes are inverted
in the construction.
The same polynomial and input map work on infinitely many
pairwise disjoint sets of primes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
The equation \(Vx(x+f)=1\) with \(x,f\) positive integers
forces \(V\) to have a denominator. Which denominators can
encode a computation when \(x\) must stay integral?
Poonen~\cite{Poonen03} used elliptic curves to obtain
undecidability over large subrings of the rationals.
Sun and Xie~\cite[Theorem~1.1]{SX} studied representations
over the ordinary integers and nonnegative integers.
Our construction changes the ring. It does not reduce their
number of unrestricted integer variables.

The earlier manuscript~\cite{Curve130} treated a plane
curve with one integral coordinate and a denominator supported
on exactly two primes. Its construction used a product of
congruences to allow the unknown positions in a prime pair.
Here a fixed pair of linear forms suffices because the second
form may have two prime factors. We apply the sieve of
Matom\"aki and Shao~\cite{MS130} and use a cubic cover to
control the individual factors. Figure~\ref{fig:blocks130}
shows how an entire block is used at once.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
 i,e \arrow[r] & t=2^i(2e+1)\arrow[d]\\
 (Z,1/(Puv)) & P,\ P+f(t)=uv \arrow[l]
\end{tikzcd}
\caption{The case of three primes. The first linear form gives
\(P\), and the second gives \(uv\). Omitting one of the three
primes removes precisely this point.}\label{fig:blocks130}
\end{figure}
\begin{definition}
Let \(\ell>5\) be a prime and define
\[
 f(t)=10\ell\Phi_\ell((1+25t)^2)^3,\quad
 x=3+f(t)^{16}(1+5Z),\quad C(t,Z,V)=Vx(x+f(t))-1 .
\]
We use \(R_U=\Z[U^{-1}]\) for a set of primes \(U\).
Let \(W_i\) enumerate the computably enumerable subsets of
\(\Z\) uniformly. Write \(I_i(e)=2^i(2e+1)\).
\end{definition}

Fix a computable nondecreasing unbounded function
\(B:\mathbb N\to\mathbb N\). The two sparsity bounds below
for the union \(S\) mean
\(\#(S\cap[1,X])\le B(\lfloor X\rfloor)\) and
\(\sum_{p\in S}p^{-\epsilon}<\infty\) for every \(\epsilon>0\).
We use a sufficiently large fixed prime \(\ell\). For the
explicit value \(65537\) we allow four denominator primes.
\begin{restated}{th:affine130}
Use the fixed cubic of Theorem~\ref{th:chen130}.
Given the sparsity function of Theorem~\ref{th:rough130},
there are pairwise disjoint uniformly recursive infinite
prime sets \(S_j\), \(j\ge0\), whose union is recursive
and satisfies both sparsity bounds of that theorem.
For every \(j,i\) and \(e\in\Z\),
\[
 \#\{(Z,V)\in R_{S_j}^2:C(I_i(e),Z,V)=0\}
                              ={\bf1}_{e\in W_i}.
\]
Every point has \(Z\) a positive integer and \(V\) the
reciprocal of a product of two or three distinct primes.
For every nonempty set of indices \(D\), taking the union
of the \(S_j\) over \(j\in D\) gives exactly \(\#D\)
points on affirmative inputs and none on negative inputs.
No designated input has an integral pair of witnesses.
\end{restated}
For instance \(I_2(-3)=-20\). A block for this input
cannot add any point at \(I_1(-3)=-10\). The proof must
exclude unintended solutions at every integer input with a
single choice of the block. References to earlier results
numbered 474 through 490 use the numbering of~\cite{Full130}.
\section{One integral coordinate on a fixed affine cubic}
\label{sec:rough130}

The equation below has two witnesses. Its first coordinate
is an ordinary integer at every solution, even when we allow
both coordinates to use the entire localisation. The second
coordinate is the reciprocal of a squarefree integer supported
on at most four primes. We allow the coefficients to have
high degree in the input.

For comparison, the manuscript \emph{Exact counts on one plane
curve with two denominator primes}~\cite{Curve130} gives
a cubic with two localised coordinates
(Theorem~476.1), a finite list of cubics with an
integral first coordinate (Theorem~485.5), and a curve
of witness degree \(5462\) with one integral coordinate
and exactly two denominator primes (Theorem~490.1).
Here the linear sieve allows us to specify the two positions
in advance. One position is prime, and the other has at most
three prime factors. We will prove that the extra factors
create no unintended solutions. The projective closure in
this construction is singular. Thus a fixed polynomial
with smooth projective cubic fibres remains a separate question.

Put \(\ell=65537\), \(\Delta=10\ell\), and define
\begin{equation}\label{eq:rough130}
\begin{aligned}
 G(t)&=\Phi_\ell\big((1+25t)^2\big),&
 f(t)&=\Delta G(t)^3,\\
 x&=3+f(t)^{16}(1+5Z),&
 y&=x+f(t),\\
 C(t,Z,V)&=Vxy-1 .
\end{aligned}
\end{equation}
Here \(\Phi_\ell(U)=1+U+\dots+U^{\ell-1}\).

\begin{theorem}\label{th:rough130}
Let \(\mathcal A\subseteq\Z\times\mathbb N\) be computably
enumerable, with \(\mathbb N\) containing zero. Fix a
computable nondecreasing unbounded function
\(B:\mathbb N\to\mathbb N\).
There is a recursive set of primes \(S\) satisfying
\[
      \#(S\cap[1,X])\le B(\lfloor X\rfloor),\qquad
      \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
It is the disjoint union of blocks \(B_{t,j}\), one for
each \((t,j)\in\mathcal A\), of two, three or four primes.
With each such pair we can associate a positive integer
\(Z_{t,j}\), effectively on enumeration of the pair. For
every \(U\subseteq S\) and each integer \(t\), the entire
set of solutions of \(C(t,Z,V)=0\) over \(\Z[U^{-1}]\) is
\[
 \left\{\left(Z_{t,j},\,1\Big/\prod_{p\in B_{t,j}}p\right):
       (t,j)\in\mathcal A,\quad B_{t,j}\subseteq U\right\}.
\]
For every integer \(t\) the curve over \(\Q\) is smooth,
geometrically integral, and isomorphic to the projective
line with three rational points removed.
\end{theorem}

\subsection{A prime and a neighbouring product}

A permitted prime is a prime greater than \(\ell\) which
is not one modulo \(\ell\). For every \(t\in\Z\),
\(f(t)>0\) and no permitted prime divides it. Indeed a
root of \(\Phi_\ell\) in characteristic different from
\(\ell\) has order \(\ell\). Further, \(3\nmid f(t)\),
as the argument of the cyclotomic polynomial is zero or
one modulo three. We have \(v_5(f(t))=1\) and
\(f(t)/f(t')\equiv1\bmod5\) for all \(t,t'\in\Z\).
The function \(f\) is injective on \(\Z\) because the
squares \((1+25t)^2\) are distinct and \(\Phi_\ell\)
is strictly increasing on the positive real axis.

\begin{lemma}\label{lem:roughprime130}
Fix \(t\in\Z\), put \(f=f(t)\), \(M=5f^{16}\),
\(c=3+f^{16}\), and let \(\alpha=7/50\).
For all sufficiently large \(N\), there are
\(\gg_t N/(\log N)^2\) primes \(P\) in
\((N/2,N-f]\) with \(P\equiv c\bmod M\) for which
\(P+f\) is a squarefree product of at most three primes
at least \(N^\alpha\). All primes in \(P(P+f)\) are
permitted.
\end{lemma}

\begin{proof}
Both \(c\) and \(c+f\) are coprime to \(M\), and both
are three modulo \(\ell\). Set
\[
    d=12/25,\quad z=N^\alpha,\quad
    \mathcal B=\frac{NM}{\varphi(M)^2(\log N)^2}.
\]
Count \(y=P+f\) for primes \(P\) in the prescribed interval
and progression. For squarefree \(m\) coprime to \(M\),
divisibility by \(m\) specifies a single reduced class
of \(P\bmod Mm\), since primes of \(f\) divide \(M\).
Thus the corresponding count is \(Xg(m)+R_m\), where
\[
 X=\frac{1}{\varphi(M)}\int_{N/2}^{N-f}\frac{du}{\log u},
 \qquad g(m)=\frac1{\varphi(m)},\qquad
 \sum_{\substack{m\le N^d,\ (m,M)=1\\m\ {\rm squarefree}}}
              |R_m|\ll_{t,A}\frac{N}{(\log N)^A}
\]
for every \(A>0\). This is the Bombieri--Vinogradov
theorem~\cite[Section~17.1]{BV130} at the two endpoints,
using partial summation and the prime number theorem.
The fixed factor \(M\) is harmless because \(d<1/2\).
The total contribution of prime powers in passing from
von Mangoldt weights to primes is
\(O_t(N^{1/2+d}(\log N)^2)\). One may use the maximal
version for partial summation, or apply the theorem
inside the integral on \([N/2,N]\).

Keep only \(y\) without a prime factor below \(z\) and
give each the weight
\[
         1-\sum_{\substack{r\mid y,\ r\ {\rm prime}\\
                    z\le r<N^{1/3}}}
                  \left(1-3\frac{\log r}{\log N}\right).
\]
If \(y\) is squarefree, has at least four prime factors
and \(y\le N\), this weight is nonpositive. Indeed extending
the sum to every prime factor gives
\(\omega(y)-3\log y/\log N\ge1\). The number of surviving
\(y\) divisible by any prime square is
\(O(N/z+\sqrt N)=o(\mathcal B)\), by summing over
\(z\le r\le\sqrt N\).

Write \(V(z)=\prod_{r<z,\,r\nmid M}(1-1/(r-1))\), with
products over primes, and let \(\gamma\) be Euler's constant.
The sieve has dimension one by Mertens' theorem, since
\[
 V(z)\sim \frac{e^{-\gamma}}{\log z}
       \frac{M}{\varphi(M)} C_M,\qquad
 C_M=\prod_{r\nmid M}\left(1-\frac{1}{(r-1)^2}\right)
                  \ge\prod_{n\ge2}(1-1/n^2)=1/2 .
\]
The standard dimension-one bound on the product from \(w\)
to \(z\) follows with relative error \(O_M(1/\log w)\)
from the same factorisation. Apply the linear sieve
\cite[Theorem~11.12]{FI129} from below at level \(N^d\),
and from above for \(r\mid y\) at level \(N^d/r\).
After division by \(2e^\gamma XV(z)\), the lower function
is \(\log(s-1)/s\) at \(s=d/\alpha=24/7\).
The upper function is \(1/s\) at
\(s=(d-\log r/\log N)/\alpha\in[22/21,17/7]\).
The remainders have total \(o(\mathcal B)\): every
upper-sieve modulus has the unique prime \(r\ge z\)
and all its other prime factors are below \(z\).
The main terms of the upper sieves sum with bounded
mass since \(\sum_{z\le r<N^{1/3}}1/(r-1)=O(1)\).
Partial summation now gives the normalised lower bound
\[
 \begin{split}
  &\frac{\alpha}{d}\log\frac{d-\alpha}{\alpha}
     -\int_{\alpha}^{1/3}
             \frac{\alpha(1-3u)}{d-u}\frac{du}{u}+o(1)\\
  &\hspace{8mm}=\frac{\alpha}{d}
     \left(\log\frac{51}{50}
              +\frac{11}{25}\log\frac{51}{22}\right)+o(1).
 \end{split}
\]
Since \(2e^\gamma XV(z)\sim C_M\mathcal B/\alpha\),
this exceeds \(\mathcal B/3\) in the original scale
for large \(N\), even after removing the prime squares.
Every positive weight is at most one.

We must still exclude \(r\mid y\) with \(r\equiv1\bmod\ell\).
If \(r\le\sqrt N\), put \(a=r\). Otherwise put \(a=y/r\).
The latter is greater than one because \(y\equiv3\bmod\ell\).
Thus in either case \(y=ab\) with
\[
  1<a\le\sqrt N,\qquad a\equiv1\text{ or }3\bmod\ell,
  \qquad (a,M)=1,
\]
and \(a,b\) have no prime factor below \(z\).
For each such \(a\) we count \(b\le N/a\) in the one
class \(b\equiv(c+f)/a\bmod M\), requiring both \(b\)
and \(ab-f\) to have no prime factor below \(z\).
We claim a uniform upper bound of \(1300\mathcal B/a\).

To see this put \(R=N^{1/8}<z\) and use the Selberg upper
bound with squarefree indices below \(R\) coprime to \(M\).
For every prime \(s<R\) outside \(M\) the forbidden
proportion is \(g_2(s)=2/s\), since \(s\nmid af\).
Extend \(g_2\) and \(h(s)=g_2(s)/(1-g_2(s))\)
multiplicatively and put \(G_R=\sum_{m<R}h(m)\) with
the indicated restrictions. For these indices set
\[
 g_2(j)\lambda_j=G_R^{-1}
      \sum_{m<R,\ j\mid m}\mu(m/j)\mu(m)h(m).
\]
Then \(\lambda_1=1\), \(|\lambda_j|\le j\). The square
of \(\sum_{j\mid b(ab-f),\,j<R}\lambda_j\) majorises
the required indicator. The coefficient of \(N/(aM)\)
is \(1/G_R\), by expanding and using
\(1/g_2(n)=\sum_{m\mid n}1/h(m)\) on the greatest
common divisor of each pair of indices, then inverting
the displayed formula. The error in the count at the
least common multiple \(l\) is \(O(2^{\omega(l)})\)
by the Chinese remainder theorem. In particular its total
is \(O(R^{4+o(1)})\). For a strict power saving here,
observe in fact that \(|\lambda_j|\le1\). Indeed
\[
  |\lambda_j| G_R
  =\prod_{s\mid j}(1+h(s))
       \sum_{\substack{m<R/j\\(m,j)=1}}h(m)
  \le G_R
\]
by expanding the product. Thus the error is
\(O(R^{2+o(1)})=o(\mathcal B/a)\) uniformly.

On the divisors of the product of allowed primes below
\(R^{1/5}\), with weights proportional to \(h\), the mean
of \(\log m\) is at most \((2/5)\log R+O(1)\).
Consequently
\[
 \frac1{G_R}\le
     2\prod_{\substack{s<R^{1/5}\\s\nmid M}}(1-2/s)
 \le (3200e^{-2\gamma}+o(1))
       \left(\frac{M}{\varphi(M)}\right)^2(\log N)^{-2}.
\]
The last estimate uses \(1-2/s\le(1-1/s)^2\).
Since \(3200e^{-2\gamma}<1300\), the claim follows.

Every \(a\) above has at most three prime factors counted
with multiplicity. Order them and fix all but the last.
The final prime is in one of two reduced classes modulo
\(\ell\). By the prime number theorem in fixed progressions
and partial summation,
\[
 \sum_a\frac1a
    \le \frac{2}{\ell-1}\sum_{j=1}^3
             \left(\log\frac{1}{2\alpha}\right)^j+o(1)
    <\frac{11}{\ell-1}
\]
for large \(N\). The sum here ranges over all permitted
choices of \(a\) in this exclusion step. Indeed all primes
are between \(N^\alpha\) and \(\sqrt N\), and
\(\log(1/(2\alpha))<1.3\).
Since \(1300\cdot11/65536<1/3\), a positive proportion
of the lower bound remains. Finally \(P\equiv3\bmod\ell\)
and \(P\nmid P+f\) for large \(N\). This proves the lemma.
\end{proof}

\subsection{Heights on finite supports}

For a finite set \(T\) of permitted primes put
\(R_T=\Z[T^{-1}]\). Use the logarithmic height
\(h(a/b)=\log\max(|a|,|b|)\) for reduced rational numbers.
All lists below take \(t\) over \(\Z\), even as \(T\)
varies.

\begin{lemma}\label{lem:roughheight130}
The list of all triples
\[
             t\in\Z,\quad Z,V\in R_T,\qquad C(t,Z,V)=0
\]
is finite and computable from \(T\). It is empty for
\(T=\varnothing\). If \(\#T\) remains bounded and its
primes are at most \(N^{O(1)}\), then
\(h(x),h(y),h(y/x),h(t)\le N^{o(1)}\) uniformly.
\end{lemma}

\begin{proof}
Both \(x,y\) are units. Write \(z=y/x\), \(H=h(z)\)
and \(L=\log f(t)\). The factor \(1+5Z\) cannot vanish.
Since \(f(t)\) has no prime divisor in \(T\), the numerator
of \(x-3\) is a nonzero multiple of \(f(t)^{16}\). Thus
\[
  16L\le h(x-3)\le h(x)+\log6
       \le H+L+\log12,\qquad H>10L ,
\]
using \(x=f(t)/(z-1)\). At all primes outside \(T\)
the order of \(1-z\) equals that of \(f(t)\). Consequently
\begin{equation}\label{eq:roughmass130}
 h(1-z)=L+\sum_{v\in T\cup\{\infty\}}\log^+|1-z|_v^{-1}.
\end{equation}
For fixed nonempty \(T\), the sum is at most
\(C_T\log(2+H)\) with effective \(C_T\) by
Gy\H ory~\cite[Proposition~5]{Gyory130}, applied to
the generators in \(T\) and scalar \(1\).
Since \(h(1-z)\ge H-\log2\), this bounds \(H\)
effectively. The bound on \(L\) bounds the integer \(t\)
effectively by~\eqref{eq:rough130}. We enumerate these
\(t,z\), recover \(x=f(t)/(z-1)\), then \(Z,V\), and
test the conditions exactly. For empty \(T\) the only
units are \(\pm1\), incompatible with \(x\equiv3\bmod5\).

For the uniform assertion we use the determinant estimate
in~\cite{Curve130}, specifically the proof of
Lemma~476.2 and the determinant argument of
Lemma~474.2 invoked there. We record precisely
the special case used here. A rational unit \(z\ne1\)
on at most \(s\) primes bounded by \(N^{O(1)}\) cannot
have \(H=h(z)\ge N^\epsilon\) along a sequence tending
to infinity, for fixed \(s,\epsilon>0\), if
\[
 \frac H2 \le
  \sum_{p\in T}\max(0,v_p(1-z))\log p\le 2H .
\]
In the determinant argument the bounded set \(T\) may
include primes with zero exponent in \(z\). To see the
precise input to that estimate, write \(z^2\) in the
generators with nonzero exponents, each a prime in \(T\).
Choose a constant \(C_0\) such that the log sum of all
primes in \(T\) is at most \(C_0\log N\).
The absolute exponents weighted by the log primes sum
to at most \(4H\), with largest exponent
\(\gg H/\log N\) in absolute value. With
\[
 D_0=\left\lfloor H/(6C_0\log N)\right\rfloor,\qquad
 Q_0=\prod_{p\in T}
           p^{\lfloor\max(0,v_p(1-z))/D_0\rfloor},
\]
rounding loses at most \(C_0\log N\) in \(\log Q_0\).
Hence \(\log Q_0\asymp\log N\), all generators are units
modulo \(Q_0\), and \(z^2\equiv1\bmod Q_0^{D_0}\).
These are the hypotheses used from the interpolation
step of Lemma~474.2 onwards, with field \(\Q\).
In particular the argument does not assume that \(1-z\)
is a unit.

If \(H\ge N^\epsilon\), the infinite place in
\eqref{eq:roughmass130} contributes \(o(H)\) by the
same logarithmic forms estimate, now with a bounded
number of generators of height \(O(\log N)\). The
bound there is \(O_s((\log N)^s\log(2+H))\), with
the constant also depending on the fixed exponent in
the prime bound. Together with \(L<H/10\), this places
the finite sum between \(H/2\) and \(2H\) for large \(N\),
a contradiction. The remaining height assertions follow
from \(x=f(t)/(z-1)\), \(y=xz\) and the formula for \(f\).
\end{proof}

\subsection{Isolating the new point}

We give the sieve argument for the product in
Lemma~\ref{lem:roughprime130}. This is a variant of the
one-variable part of Lemma~476.3
in~\cite{Curve130}. In particular we must allow arbitrary
powers of each separate new prime.

\begin{lemma}\label{lem:roughcube130}
Fix \(f>0\), an integer, and \(1\le k\le3\).
Consider positive integer tuples \(v_1,\ldots,v_k\)
with \(v_j\ge N^\alpha\), where \(\alpha=7/50\),
\(N/2<U:=\prod_jv_j\le N\), and put \(P=U-f\).
Let
\[
       \mathcal X=c_1 P^{a_0}\prod_{j=1}^k v_j^{a_j},
   \qquad
       \mathcal Z=c_2 P^{b_0}\prod_{j=1}^k v_j^{b_j},
\]
where the absolute integer exponents and heights of the
nonzero rational coefficients are \(N^{o(1)}\).
Suppose \(\mathcal Z\) is nonconstant and is not a
fractional linear permutation of \(0,1,\infty\) applied
to \(U/(U-f)\), as a rational function.
Then
\begin{equation}\label{eq:roughcube130}
        \mathcal X(\mathcal Z-1)/\Delta
                  \quad\text{is a rational cube}
\end{equation}
on at most \(N^{1-\alpha/5+o(1)}\) such tuples.
\end{lemma}

\begin{proof}
Use \(O((\log N)^k)\) dyadic boxes
\(L_j\le v_j<2L_j\) meeting the range. We have
\(L_j\ge N^\alpha/2\) and \(\prod L_j\le N\).
Choose \(i\) with \((b_i,b_0)\ne(0,0)\). Fix the
other entries and put \(W=\prod_{j\ne i}v_j\), so
\(U=Wv_i\). As a function of \(U\),
\[
   \mathcal Z=c_2\left(\prod_{j\ne i}v_j^{b_j-b_i}\right)
                      U^{b_i}(U-f)^{b_0}.
\]
If this is a permutation of the indicated kind after
specialisation, some \(b_j\ne b_i\) with \(j\ne i\),
since otherwise the permutation would hold identically.
For each of the six permutations the scalar is prescribed.
Fixing all entries other than \(v_i,v_j\) leaves at most
one positive \(v_j\) because its exponent in the scalar
is nonzero. These exceptional tuples cost
\(O(N^{1-\alpha})\) in the box.

For every remaining choice of the other entries,
\(\mathcal Z\) has all zeros and poles in
\(\{0,f,\infty\}\) but some point of the fibre of one
outside that set. Indeed if the three fibres of \(0,1,\infty\)
used only three points in total, Riemann--Hurwitz would
give degree one and the excluded permutation. At a point
of the fibre of one outside these endpoints the multiplicity
is at most two by the logarithmic derivative
\[
             b_i/U+b_0/(U-f).
\]
Here \(\mathcal X\) is a unit. These facts persist modulo
every prime \(r\equiv1\bmod3\) in
\([L_i^{1/5},2L_i^{1/5}]\), except for \(N^{o(1)}\)
primes. Indeed discard primes dividing \(Wf\Delta\),
or a numerator or denominator of either specialised
scalar. The degrees are smaller than \(r\) for large \(N\),
so ramification is tame and the nonzero exponents and
their nonzero sums remain nonzero modulo \(r\).
In degree one also discard primes at which the remaining
endpoint takes the value one. Its difference from one
is nonzero by the preceding exclusion and has height
\(N^{o(1)}\), as do the specialised scalars.

The rational function in~\eqref{eq:roughcube130} thus
has a zero of order one or two over the algebraic closure
of the residue field. Adjoining its cube root gives a
geometrically integral curve of genus \(N^{o(1)}\) by
Riemann--Hurwitz, since both the numerator and denominator
degrees are \(N^{o(1)}\). Its smooth projective model has
at most \(r+1+N^{o(1)}\sqrt r\) rational points by
Hasse--Weil. Each nonzero cube value away from the poles
and zeros gives three points. Allowing all exceptional
residues at poles, zeros and endpoints still permits at
most half the residue classes for large \(N\). This applies
to \(v_i\) since \(r\nmid W\).

For completeness let \(L=L_i\) and let \(J\) be the
number of remaining primes, so
\(J\gg L^{1/5}/\log L\) by the prime number theorem
in progressions. Centre the indicator of the allowed
residues for each prime by subtracting its mean over
a period. The sum of these centred indicators is at least
\(J/2\) at a global solution. Its second moment on
\([L,2L)\) is \(O(LJ+J^2L^{2/5})\). For two distinct
primes the product has mean zero over their common period
by the Chinese remainder theorem, leaving an error no
larger than that period. Thus there are
\(O(L/J+L^{2/5})\) possibilities for \(v_i\).
Multiplying by the numbers of choices of the other entries
and summing the boxes proves the assertion.
\end{proof}

\begin{lemma}\label{lem:roughnew130}
For every finite permitted support \(T\) and every
\(t\in\Z\) one can effectively adjoin a block of two,
three or four arbitrarily large permitted primes so that
the entire list of Lemma~\ref{lem:roughheight130} acquires
exactly one new entry. Its input is \(t\), its first
witness is a positive integer and its second witness is
the reciprocal of the product of the block.
\end{lemma}

\begin{proof}
Use the primes \(P\) of Lemma~\ref{lem:roughprime130},
and write \(f=f(t)\) temporarily. Their associated products
\(U=P+f=v_1\cdots v_k\) have \(1\le k\le3\) distinct
prime factors. Order the \(v_i\) increasingly. For
large \(N\), all \(P,v_i\) are new, and adjoining them
gives a support \(T'\) on which
\[
     Z_0=\frac{P-3-f^{16}}{5f^{16}},\qquad
     V_0=\frac1{PU}
\]
is the required new entry. Put \(x_0=P\), \(z_0=U/P\).

Consider any new entry at \(t'\in\Z\), writing
\(x',y',z'=y'/x'\) for its two units and their ratio.
By Lemma~\ref{lem:roughheight130} the heights of
\(x'\) and \(z'\) are \(N^{o(1)}\). Consequently
these two numbers are specialisations of at most
\(N^{o(1)}\) pairs of expressions
\(\mathcal X,\mathcal Z\) as in
Lemma~\ref{lem:roughcube130}, including the possibility
that \(\mathcal Z\) is constant. Indeed all prime
exponents have absolute value at most the height divided
by \(\log2\), and only \(\#T+4\) exponent positions
and a sign are needed for each number. The coefficients
are old units of height \(N^{o(1)}\). The forms can
therefore be listed for counting purposes independently
of the choice of \(P\) in the interval. The identity
\[
       x'(z'-1)/\Delta=G(t')^3
\]
supplies the cube test. The union of all the exceptional
sets in Lemma~\ref{lem:roughcube130} costs
\(N^{1-\alpha/5+o(1)}\) choices of \(P\), counting
tuples as an upper bound.

If \(\mathcal Z\) is constant, \(z'\ne1\) is an old
unit. Over all possible constants the nonzero numerators
of \(z'-1\) have \(N^{o(1)}\) distinct prime divisors
in total, by their heights. Discard choices for which
one of these divides \(P(P+f)\) as a new prime.
Each such prime is at least \(N^\alpha\) and costs
\(O(N^{1-\alpha}+1)\) choices. For a remaining choice,
\(z'-1\) is a unit at every new prime, and \(f(t')\)
is as well. Hence \(x'=f(t')/(z'-1)\) and \(y'=x'z'\)
are old units. Since \(5f(t')\) is prime to the new
primes, the two witnesses were already in \(R_T\).

In the remaining case \(z'\) is one of the six
permutations of \(z_0\). Both numbers reduce to one
at five, so only \(z'=z_0\) or \(1/z_0\) is possible.
But
\[
       \frac{z'-1}{z_0-1}
          =\frac{f(t')}{f(t)}\frac{x_0}{x'}\equiv1\bmod5,
\]
since \(x_0,x'\equiv3\bmod5\). The reciprocal gives
\(-1/z_0\equiv-1\bmod5\), so \(z'=z_0\). Thus
\(f(t')/f(t)=x'/x_0\) is a \(T'\)-unit. Neither positive
integer \(f(t')\) nor \(f(t)\) has any prime factor
in \(T'\), so they are equal. Injectivity gives \(t'=t\).
Now \(x'=x_0\), which recovers both witnesses uniquely.

All discarded sets together have size \(o(N/(\log N)^2)\).
Hence such blocks exist above any prescribed cutoff.
For effectiveness enumerate candidates and compare the
two complete finite lists by Lemma~\ref{lem:roughheight130}.
Only the termination proof uses the asymptotic estimates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rough130}]
Enumerate \(\mathcal A\) without repetitions. In successive
rounds serve at most one waiting pair, in order of arrival,
using Lemma~\ref{lem:roughnew130} with the current support,
initially empty. Continue all rounds even when no requests
remain. If the current support has size \(m\), require
all new primes to exceed every old prime, the round number,
\(2^{(m+4)^2}\), and an integer at which \(B\) reaches
at least \(m+4\). These are finite requirements. Every
request is eventually served. Each round terminates, so
simulating the first \(p\) rounds decides membership of
a given prime \(p\). The growth bounds give both sparsity
claims.

The empty support admits no solution. Over the union
\(S\), every solution belongs to a finite stage, whose
only new point was the prescribed one. Passing to any
\(U\subseteq S\) retains precisely the entries for which
the denominator of \(V\) is supported in \(U\), since
\(Z\) is integral. This gives the asserted formula.
For fixed \(t\), the invertible affine coordinate \(x\)
identifies the curve over \(\Q\) with the affine line
minus \(0,-f(t)\), via \(V=1/(x(x+f(t)))\).
Its homogeneous equation in coordinates \([x:V:w]\)
is \(Vx(x+f(t)w)=w^3\), singular at \([0:1:0]\).
\end{proof}

\begin{corollary}\label{cor:rough130}
One recursive support \(S\) and the fixed polynomial
\(C\) of~\eqref{eq:rough130} represent every computably
enumerable subset of \(\Z\) with a polynomial input map
and at most one solution. This remains true with witnesses
restricted to \(\Z_{>0}\times\Z[S^{-1}]\).
\end{corollary}
\begin{proof}
Let \(W_i\), \(i\ge0\), enumerate the computably enumerable
subsets of \(\Z\). Use
\[
 b=(4e+1)^2,\qquad I(i,e)=(i+b)(i+b+1)+2b .
\]
The first expression is injective on \(\Z\) and the
second is twice the Cantor pairing on nonnegative integers.
Apply Theorem~\ref{th:rough130} to the pairs
\((I(i,e),0)\) with \(e\in W_i\). At \(t=I(i,e)\)
the solution count is exactly the indicator of \(e\in W_i\).
The same construction using the pairs \((I(i,e),j)\)
for distinct outputs \(j\) of program \(i\) instead gives
their exact number on another single support.
\end{proof}
\section{At most three denominator primes by Chen's sieve}
\label{sec:chen130}

\begin{theorem}\label{th:chen130}
In Theorem~\ref{th:rough130} and Corollary~\ref{cor:rough130}
one can require each block to have two or three primes,
on replacing \(65537\) in \eqref{eq:rough130} by a sufficiently
large fixed prime \(\ell\). The choice is independent of
the input and the enumeration.
\end{theorem}

\begin{proof}
Use the notation \(f=f(t), M=5f^{16}, c=3+f^{16}\)
of Lemma~\ref{lem:roughprime130} with the new \(\ell>5\).
Apply the Chen sieve of Matom\"aki and Shao
\cite[Hypothesis~6.3 and Theorem~6.4]{MS130} on
\(x_0\le n<2x_0\), writing \(x_0\) here as \(X\), to
\[
       L_1(n)=Mn+c,\qquad L_2(n)=Mn+c+f,\qquad \omega_n=1 .
\]
All coefficients are fixed positive integers as \(X\)
tends to infinity. At primes dividing \(M\) there are no
forbidden classes, and at other primes there are two,
fewer than the prime. Hence the pair is admissible and
its singular series is \((M/\varphi(M))^2 C_M\), where
\(C_M\ge1/2\) is as in Lemma~\ref{lem:roughprime130}.

We check Hypothesis~6.3. In both distribution estimates
the allowed moduli \(r\) are coprime to \(M\) since every
prime of \(f\) divides \(M\). For (1), \(r\mid L_2(n)\)
puts \(L_1(n)\) in one reduced class modulo \(Mr\).
Use Bombieri--Vinogradov as before, with any fixed
logarithmic saving up to \(2MX^{1/2-\epsilon}\), where
\(\epsilon>0\) is the constant in that theorem of
Matom\"aki and Shao. The integral main term differs from
\[
          \frac{M}{\varphi(Mr)}
          \sum_{X\le n<2X}\frac1{\log L_1(n)}
\]
by \(O_M(1/\varphi(Mr))\). The permitted well-factorable
weights are bounded by one. Their convolutions with the
indicated prime intervals are bounded by an absolute
constant since each contributing prime is at least
\(X^{1/10}\).

For (2) and (3) use either of the sets \(B_j\) in
\cite[(6.2)]{MS130}, intersected with
\([L_2(X),L_2(2X))\), and write \(b(m)\) for its indicator.
We verify, for \(Q=2MX^{1/2-\epsilon}\) and any fixed \(A>0\),
\begin{equation}\label{eq:chenbv130}
 \sum_{d\le Q}\max_{(a,d)=1}
 \left|\sum_{m\equiv a\bmod d} b(m)
           -\frac{\sum_m b(m)}{\varphi(d)}\right|
               \ll_{M,A} X(\log X)^{-A}.
\end{equation}
All prime factors are at least \(X^{1/10}\). The principal
characters therefore cost \(O_M(X^{9/10}\log X)\) in
replacing the coprime count by the total count, using
\(\sum_{d\le Q}1/\varphi(d)\ll\log X\). For nonprincipal
characters write \(d=hl\), with \(h>1\) the conductor.
Orthogonality bounds their contribution by
\[
 \sum_{l\le Q}\frac1{\varphi(l)}
 \sum_{1<h\le Q/l}\frac1{\varphi(h)}
   \sum_{\chi\bmod h}^{*}
    \left|\sum_{(m,l)=1}b(m)\chi(m)\right|,
\]
where the star denotes primitive characters.

Represent \(m\) by its sorted triple of primes. Membership
is the union over the six possible assignments of these
primes to the three roles in (6.2). Use inclusion-exclusion,
so multiple representations cause no additional weight.
Each intersection imposes a bounded number of comparisons
of monomials and individual prime cutoffs. For
\(h\le(\log X)^B\), fix two of the primes. The remaining
prime runs over intervals with upper endpoint at most
\(O_M(X)\) divided by the product of the two fixed primes.
Siegel--Walfisz gives arbitrary logarithmic saving since
all nonempty intervals have endpoints at least
\(X^{1/10}\), up to rounding. Excluding divisors of \(l\)
costs \(O(\log X)\) per pair and there are
\(O_M(X^{9/10}\log X)\) pairs. Summation by the harmonic
bound for the other two variables gives the required
saving even after the factor \((\log X)^{B+1}\).

For larger conductors split all three primes into dyadic
intervals, and write \(U\) for the first length scale
and \(V\) for the product of the other two. In boxes
meeting the conditions \(UV\asymp_M X\) and
\(U,V\gg X^{1/10}\). Each mixed comparison separates
into products of bounded one-variable factors with total
absolute coefficient sum \(O_M(\log X)\). Here are details
for this familiar Fourier step. With \(X\) integral,
each mixed comparison in (6.2), the ordering and the
product interval compares positive integers of size
\(O_M(X^4)\), using an integer endpoint for the product
interval. Distinct logs differ by \(\gg_M X^{-4}\).
Replace each prime log by \(\lfloor X^{10}\log p\rfloor\),
and scale and round the constant logs in the same way.
The difference of the resulting sums is within \(20\)
of the scaled exact difference. Thus equality and both
strict inequalities are interval tests on the difference
with thresholds \(\pm20\). Take the discrete Fourier
expansion modulo \(X^{12}\), large enough to avoid aliasing
of signed differences. The absolute coefficient sum is
\(O(\log X)\) by the geometric sum formula. Each frequency
separates exactly. Individual cutoffs and coprimality to
\(l\) can be left in the factors.

Consequently, up to fixed powers of \(\log X\), on a block
\(H<h\le2H\) the inner character average is bounded by
\[
   \frac1H\sqrt{(H^2+U)U\,(H^2+V)V}
       \ll_M X/H+H\sqrt X+X^{19/20}.
\]
Indeed apply Cauchy--Schwarz and the multiplicative
large sieve for primitive characters~\cite[Chapter~16]{BV130}
to the two factors. The coefficients of the product of
two primes have modulus at most two. The estimate is
uniform in \(l\), and summing \(1/\varphi(l)\) loses only
a logarithm. Taking \(B\) sufficiently large in terms of
\(A\) proves \eqref{eq:chenbv130}.

For (2) the count with \(r\mid L_1(n)\) uses a reduced
class modulo \(Mr\). Apply \eqref{eq:chenbv130} at \(Mr\)
and at \(M\), using
\(\varphi_{L_2}(r)=\varphi(Mr)/\varphi(M)\).
The latter error is multiplied by \(O(\log X)\).
For (3) the estimate at \(M\) gives the required relative
error since the total count is \(\gg_M X/\log X\).
For this last bound choose small fixed intervals of
exponents \(a,b\) strictly inside the integration region
of \cite[(6.3)]{MS130}. Choose the first two primes with
logarithms to base \(X\) in those intervals, then the
third in the interval specified by the product. The
prime number theorem and partial summation give the
bound, with at most six representations per product.
This completes the three checks.

Theorem~6.4 of~\cite{MS130} now yields at least
\[
       \frac{\delta_0}{3}
       \left(\frac{M}{\varphi(M)}\right)^2
                   \frac{X}{(\log X)^2}
\]
values of \(n\) for large \(X\), with \(P=L_1(n)\)
prime and \(L_2(n)\) having at most two prime factors,
all at least \(X^{1/10}\). Here \(\delta_0>0\) is absolute.
Squares cost \(O_M(\sqrt X)\) choices.
Since \(P\) and \(P+f\) are three modulo \(\ell\), the
only possible forbidden large prime occurs in a product
\(P+f=uv\) with \(u<v\) prime, \(u\equiv1\) or
\(3\bmod\ell\). For fixed \(u\), count \(v\) in the
one class \((c+f)/u\bmod M\) within the interval imposed
by \(X\le n<2X\), requiring \(v\) and \(uv-f\) prime.
The Selberg calculation of Lemma~\ref{lem:roughprime130}
with \(R=X^{1/12}\) gives
\[
         \ll \frac{X}{u(\log X)^2}
                       \left(\frac M{\varphi(M)}\right)^2
\]
with an absolute implied constant once \(X\) is sufficiently
large in terms of the fixed data. Indeed the progression
has \(X/u+O(1)\) terms, both prime values and \(u\)
exceed \(R\), and \(R^{2+o(1)}=o_M(X/(u(\log X)^2))\)
since \(u\le\sqrt{L_2(2X)}\).
The sum of \(1/u\) over the two classes in this range
starting at \(X^{1/10}\) is
\((2\log5+o_M(1))/(\ell-1)\). Thus one sufficiently large
fixed \(\ell\) leaves a positive proportion of the lower
bound for every fixed input. This argument makes no
numerical claim about the threshold for \(\ell\).

Finally take \(N=L_2(2X)\). Then
\(N/2<P+f\le N\), all fresh primes exceed \(N^{1/11}\)
for large \(X\), and \(Z=n\) in \eqref{eq:rough130}.
Lemmas~\ref{lem:roughcube130} and~\ref{lem:roughnew130}
apply with \(\alpha=1/11\) and \(1\le k\le2\):
their estimates use only a fixed positive exponent and
the indicated product range. The total exceptional count
is \(o_M(X/(\log X)^2)\). The same finite-list search
and scheduling prove the theorem, using three as the
maximum block size.
\end{proof}
\subsection{Affine inputs on disjoint sets of primes}
\label{sec:affine130}

We can use one support for every program and distribute the
same task among infinitely many disjoint supports. This also
lowers the degree of the change of input in
Corollary~\ref{cor:rough130} to one. Let \(W_i\), \(i\ge0\),
be a uniform enumeration of the computably enumerable subsets
of \(\Z\), and put \(I_i(e)=2^i(2e+1)\). For a set of
primes \(U\) write \(R_U=\Z[U^{-1}]\).

\begin{theorem}\label{th:affine130}
Use the fixed cubic of Theorem~\ref{th:chen130}.
Given the sparsity function of Theorem~\ref{th:rough130},
there are pairwise disjoint uniformly recursive infinite
prime sets \(S_j\), \(j\ge0\), whose union is recursive
and satisfies both sparsity bounds of that theorem.
For every \(j,i\) and \(e\in\Z\),
\[
 \#\{(Z,V)\in R_{S_j}^2:C(I_i(e),Z,V)=0\}
                              ={\bf1}_{e\in W_i}.
\]
Every point has \(Z\) a positive integer and \(V\) the
reciprocal of a product of two or three distinct primes.
For every nonempty set of indices \(D\), taking the union
of the \(S_j\) over \(j\in D\) gives exactly \(\#D\)
points on affirmative inputs and none on negative inputs.
No designated input has an integral pair of witnesses.
\end{theorem}

\begin{proof}
The images of the \(I_i\) are pairwise disjoint by the exact
power of two in a nonzero integer. Apply
Theorem~\ref{th:chen130} to
\[
        \mathcal A=\{(I_i(e),j):e\in W_i,\ j\in\mathbb N\}.
\]
Put each block with second label \(j\) in \(S_j\).
To decide membership of \(p\) in \(S_j\), simulate the
first \(p\) rounds of the scheduling algorithm and inspect
the labels. All future primes exceed \(p\). Each \(S_j\)
is infinite since the enumeration includes \(\Z\).
The assertion for every union now follows from the exact
solution formula for arbitrary subsets of the full support.
The empty subset gives the integral assertion.
\end{proof}

\begin{example}
For \(i=2,\ e=-3\) we get \(I_2(-3)=-20\).
The exact power of two in \(20\) is \(4\), so decoding
gives \(i=2\) and \((-20/4-1)/2=-3\).
If the enumeration has \(W_2=\Z\), an allowed choice,
then over the support \(S_0\cup S_4\) the equation at
\(-20\) has exactly two points, one from each block.
The two rings intersect in \(\Z\), where there is no point.
This count follows from the construction and does not require
a numerical search for the two blocks.
\end{example}

Two variants follow by changing only the labels. For any
fixed computably enumerable relation of outputs \(k\) of
program \(i\) at \(e\), use labels \(\langle j,k\rangle\)
given by any computable pairing with computable inverse,
and assign blocks by the first component. The number of
points on each support is exactly the number of distinct
outputs. Alternatively, repeat every affirmative request
infinitely often on each support. Finite deletion of primes
then preserves every represented set on every support, with
infinitely many witnesses for each affirmative input.
The assertion about uniqueness belongs to the unrepeated
construction.

On every single \(R_{S_j}\) the one-variable problem is
decidable by factoring over \(\Q\) and testing the reduced
denominators of the finitely many rational roots, with the
zero polynomial handled separately. The two-variable
problem is undecidable by taking a nonrecursive \(W_i\).
In fact it suffices to allow the first coordinate to range
over \(\Z\) and the second over \(R_{S_j}\). The prime sets
are part of the construction. These counts do not imply
undecidability over \(\Z\).
\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}